\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={The leading constant for explicit affine witness isolation},
 pdfauthor={William Bergamo},
 pdfsubject={An implication of singleton probability C/n for every fixed C greater than one},
 pdfkeywords={witness isolation, circuit complexity, affine hashing, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\np}{\mathsf{NP}}
\newcommand{\pp}{\mathsf P/\mathsf{poly}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\Sol}{\operatorname{Sol}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 004 \quad / \quad RESEARCH DRAFT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} The leading constant for explicit\\[3pt] affine witness isolation\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 16 December 2026\par}
\end{center}
\begin{abstract}
Suppose a randomized polynomial-size circuit reads a Boolean circuit
on $n$ witness bits and selects a system of binary linear equations.
If it retains exactly one witness with probability at least $C/n$ on
every nonempty affine solution set, for any fixed $C>1$, then
$\np\subseteq\pp$. This answers the constant-scale question of Ben
Daniel in this range. We combine many source instances on a single
witness register. An affine filter has a short description regardless
of the number of sources. A bound on singleton intersections then
gives a distinguishing test that needs only one known witness.
\end{abstract}

\section{The question}

A satisfying assignment is a \emph{witness}. Valiant and Vazirani
\cite{vv} used random hashing to reduce satisfiability to distinguishing
one witness from none. Their isolation probability has order
$1/n$. How much can a procedure improve this guarantee by reading the
entire circuit before choosing its equations?

For general pruning procedures, Dell, Kabanets, van Melkebeek and
Watanabe \cite{dkmw} proved a circuit consequence for success above
$2/3$. Ben Daniel \cite{bdc} obtained it for every positive constant.
For explicit affine filters, Ben Daniel \cite{bda} reached
$\Omega(n^{-\delta})$ for each fixed $\delta<1$ and asked about $C/n$.

\begin{theorem}\label{main}
Fix a real $C>1$. Suppose a randomized nonuniform polynomial-size
isolator outputs explicit $A,b$ over $\F$ and, for all sufficiently
large $n$ and every circuit $H$ with nonempty affine
$\Sol(H)\subseteq\F^n$, satisfies
\[
  \Pr\bigl[\,|\Sol(H)\cap\{z:Az=b\}|=1\,\bigr]\ \ge\ C/n.
\]
Then $\np\subseteq\pp$.
\end{theorem}

The implication is conditional. We construct no isolator meeting the
hypothesis and make no claim at $C=1$.

\newpage
\section{One witness register}

\field{Model}
The $n$ witness coordinates are ordered. Circuit size, advice, seed
length and output length are polynomial in the input description
length. The seed consists of independent fair bits. All coefficients
and the number of rows may depend on the input and seed. We can pad
unused rows with $0=0$. No basis of the solution set is supplied.
Two descriptions of the same predicate may yield different filters.

Fix a two-input-gate verifier $H(u,x)$ with $a$ parameter bits and
$q$ witness bits. Let $L$ bound $a,q$ and its gate count. Our first
goal is a polynomial-size circuit separating $Y$ from $N$, where
\[
  Y=\{u:|\{x:H(u,x)=1\}|=1\},\qquad
  N=\{u:|\{x:H(u,x)=1\}|=0\}.
\]
It may answer arbitrarily elsewhere. For $u\in Y$ write $w(u)$ for
the unique witness. We use $m$ independent random regions
$R_1,\ldots,R_m\subseteq\F^d$, each given by affine equations. For
parameter strings $u_1,\ldots,u_m$ compile
\begin{equation}\label{pool}
     G(v,x)=\bigvee_{j=1}^m \bigl([v\in R_j]\wedge H(u_j,x)\bigr).
\end{equation}
The same $x$ occurs in every term. The arity is $n=d+q$, even when
$m$ is a large polynomial in $L$. The description uses a fixed layout
for each region list, with the $u_j$ written into literal slots. All
sizes below are polynomial in $L$ for fixed $C$ and a fixed isolator.

\field{The test}
Let $F$ be the affine set described by the output, possibly empty.
For a designated $i$ with $u_i\in Y$ use the bit
\begin{equation}\label{score}
    S_i(F)=\ind{|F\cap(R_i\times\{w(u_i)\})|=1}.
\end{equation}
The compiler never designates $i$. Given its witness, the test
simply appends the region equations and fixes $x=w(u_i)$.

\begin{lemma}\label{compress}
There are at most $2^b$ possible retained sets, where
$b=1+n(n+1)$. The test in \eqref{score} has polynomial circuit size.
\end{lemma}
\begin{proof}
A consistent system has an affine retraction $T$ onto its solutions.
Store a consistency bit, $T(0)$ and $T(e_i)$ for all unit vectors.
These determine $T$, and its fixed points are exactly the solutions.

Start with the identity. To add $r(z)=0$ let $g=r\circ T$. If $g$
is constant, keep the map and record inconsistency if $g=1$.
Otherwise choose $j$ with $g(e_j)\ne g(0)$. Replace $T(z)$ by
\[
       T(z)+g(z)\bigl(T(e_j)+T(0)\bigr).
\]
The added direction preserves all old equations and flips the new
one. Every common solution stays fixed. Each step uses polynomially
many Boolean gates on the stored values. The final set is a singleton
exactly when consistent with a constant retraction.
\end{proof}
\newpage
\section{Singleton intersections with a random region}

We need an upper bound for a fixed slice of a filter. A convenient
way to get the leading constant is to expose the equations one by
one and charge each singleton to a decrease in a potential.

\begin{lemma}\label{region}
Let $k,t$ be positive integers and $d\ge 3k+t$. Choose $j$ uniformly
from $\{0,\ldots,t-1\}$. Define $R$ by $2k+j$ independent uniform
affine equations in $d$ bits. Then
\[
  \Pr[R\ne\varnothing]\ge 1-1/k,\qquad
  \Pr[|B\cap R|=1]\le \frac{1+1/k}{t}
\]
for every fixed affine $B\subseteq\F^d$, including the empty set.
\end{lemma}

\begin{proof}
A random row has a uniform coefficient vector and an independent
uniform right-hand side. It retains each point with probability $1/2$
and each distinct pair with probability $1/4$. For a set of size $s$,
write $X$ for the number of survivors. Thus
\begin{equation}\label{mom}
       \E X=s/2,\qquad \E X^2=(s^2+s)/4 .
\end{equation}
After $a$ rows the mean is $s/2^a$ and the expected number of ordered
distinct surviving pairs is $s(s-1)/4^a$. In particular the variance is
at most the mean. Starting with the entire space and using
$a=2k+j$, the mean is at least $2^k\ge k$. Chebyshev's inequality gives
the claim about emptiness.

For the other claim define $\Phi(s)=2s/(2s-1)$, including $\Phi(0)=0$.
An affine set can be cut to zero, half or all of its size. For $s\ge2$,
on these three values of $X$ we have
\[
    \Phi(X)=\frac{(6s-2)X-4X^2}{(2s-1)(s-1)}.
\]
Substitution of \eqref{mom} gives $\E\Phi(X)=\Phi(s)$. For $s=1$
the expected potential drops from two to one. For $s=0$ it stays
zero. Thus, writing $S_a$ for the number left from $B$ after $a$ rows,
\[
   \Pr[S_a=1]=\E\Phi(S_a)-\E\Phi(S_{a+1}).
\]
The sum of these probabilities over $2k\le a<2k+t$ is at most
$\E\Phi(S_{2k})$. If $|B|>k$, this is at most
$\Phi(|B|)\le 1+1/k$. If $|B|\le k$, use $\Phi(s)\le2s$ to bound it by
$2k/2^{2k}\le1$. Divide by $t$.
\end{proof}

The $2k$ initial rows control very small slices. The extra $k$
ambient coordinates protect the nonempty promise. The distribution
is a proof device. Its exact uniform choice of $j$ requires no
bounded-bit implementation in the final circuit.

\newpage
\section{Choosing a filter after seeing the regions}

Fix $u_1,\ldots,u_m\in Y$. For a fixed $F$ the $m$ scores in
\eqref{score} are independent, even when some witnesses coincide.
Lemma~\ref{region} bounds their means by
$\mu=(1+1/k)/t$, since the slice of $F$ at each witness is affine
or empty. We need to allow the actual filter to depend on every
region and on the source descriptions.

\begin{lemma}\label{selection}
If at most $2^b$ choices of $F$ are available, any rule selecting
one of them after observing the regions satisfies, for $0<\tau\le1$,
\begin{equation}\label{upper}
    \tau\,\E\sum_{i=1}^m S_i(F)\ \le\ b+m(\tau\mu+\tau^2).
\end{equation}
\end{lemma}

\begin{proof}
For $|z|\le1$ we have $e^z\le1+z+z^2$ by the exponential series.
For a fixed $F$ this gives
\[
   \E\exp\left(\tau\sum_i S_i(F)\right)
     =\prod_i\E e^{\tau S_i(F)}
     \le \exp\bigl(m(\tau\mu+\tau^2)\bigr).
\]
Pointwise the exponential for the selected filter is bounded by the
sum of the exponentials for all choices. Since $2^b\le e^b$, the
expectation of this sum is at most $\exp(b+m(\tau\mu+\tau^2))$.
The conclusion follows from convexity. Equivalently, if
$\E e^Z\le e^r$, apply $1+Z-r\le e^{Z-r}$ and average.
\end{proof}

In particular the bound holds for the output of the isolator on
\eqref{pool}. No correctness guarantee has been used here. When
several source strings lie in $Y$, the union in \eqref{pool} need
not be affine.

\field{The other experiment}
For each $i$, keep $u_i$ and replace every other entry by a string in
$N$. The full solution set is now $R_i\times\{w(u_i)\}$. If the region
is nonempty this set meets the promise, and \eqref{score} is exactly
the event of successful isolation. If the region is empty we use the
lower bound zero. Thus in this experiment the mean score is at least
\begin{equation}\label{lower}
       v=\frac Cn\left(1-\frac1k\right).
\end{equation}
There are $m$ different final experiments. In the initial experiment
all $m$ scores refer to the same output. That distinction lets us use
Lemma~\ref{selection} only where its joint bound is needed.

\field{The cost of observing the sample}
Dividing \eqref{upper} by $\tau m$ gives
\[
  \E\left[\frac1m\sum_i S_i(F)\right]
       \le \mu+\tau+\frac{b}{\tau m}.
\]
It is the number of bits needed to specify the \emph{set} $F$ that
matters. The raw output may have far more than $m$ bits, because
the description of $G$ grows with $m$. The retraction in
Lemma~\ref{compress} removes that dependence.

\newpage
\section{From the gap to a circuit test}

Take an arbitrary distribution $p$ on $Y\times N$ and draw
$m$ independent pairs $(u_j^+,u_j^-)$ from it. Draw the regions
independently of these pairs. For each protected index $i$, start
with the list of positive entries. At step $j$ replace $u_j^+$ by
$u_j^-$ unless $j=i$. Run the isolator at each stage and evaluate
the score at $i$ using $w(u_i^+)$. Only the expectations matter, so
the runs can share their random bits.

For a Boolean test $f$ on a parameter string put
\[
          D_f(u^+,u^-)= f(u^+)-f(u^-).
\]

\begin{lemma}\label{hybrid}
Suppose $\eta>0$ and $0<\tau\le1$ satisfy
\begin{equation}\label{gap}
   b + m(\tau\mu+\tau^2)+2\tau m^2\eta < \tau m v .
\end{equation}
For every $p$ there is a polynomial-size Boolean circuit $f$ with
$\E_p D_f\le-2\eta$. The size bound is independent of $p$.
\end{lemma}

\begin{proof}
Consider a step $j\ne i$. Fix the other pairs, all regions and the
isolator's coins. In the resulting experiment a circuit $f$ can place
its input string in position $j$, run the isolator and compute
\eqref{score} using Lemma~\ref{compress}. It has the witness of the
unchanged entry $i$ as advice. It needs no witness for position $j$.

The conditional expected score before the replacement minus the one
after it is $\E_p D_f$. Indeed, the unfixed pair still has law $p$,
and the same circuit tests either of its entries. If every such test
had $\E_p D_f>-2\eta$, the expected score could increase by at most
$2\eta$ at each step. The skipped step has zero change.

Summing over all $m$ steps and $m$ protected indices bounds the
increase by $2m^2\eta$. The initial sum satisfies \eqref{upper}, even
after averaging over all positive lists. The final sum is at least
$mv$ by \eqref{lower}. This contradicts \eqref{gap}.
\end{proof}

\field{Why advice stays small}
Each individual test hardwires one list of regions, one setting of
the other input strings, one witness and one seed. It uses just one
specialized isolator circuit. The argument does not store a table
of choices for every possible region list. In the next step we select
only polynomially many tests.

\field{An example with three entries}
Protect the second entry. With the skipped step suppressed the lists are
\[
  (u_1^+,u_2^+,u_3^+)
  \ \longrightarrow\ (u_1^-,u_2^+,u_3^+)
  \ \longrightarrow\ (u_1^-,u_2^+,u_3^-).
\]
In both comparisons the test intersects the output with exactly
$R_2\times\{w(u_2^+)\}$. The first two lists may fall outside the
promise. At the last list the score necessarily equals the indicator
of isolating a witness of the whole circuit.

\newpage
\section{Parameters and exact separation}

Choose an integer $k\ge10$ with $1+10/k\le C$. Let $n_0$ be the
arity threshold of the isolator. For a verifier of size bound $L$ put
\[
  t=k(3k+L+n_0+1),\qquad d=3k+t,\qquad
  n=d+q,\qquad n_* = d+L .
\]
Then $n\ge n_0$ and $nk\le t(k+1)$. Write
\[
  b_* = 1+n_*(n_*+1),\qquad
  m=(b_*+1)(kt)^2,\qquad \tau=\frac1{kt},\qquad \eta=\frac{\tau}{m}.
\]
In particular $b<m\tau^2$. From $(k+1)(k+6)\le(k+10)(k-1)$ we get
\[
 v\ge \frac{(k+10)(k-1)}{kt(k+1)}
      \ge \frac{k+6}{kt}=\mu+5\tau.
\]
The left side of \eqref{gap} is strictly less than
$\tau m(\mu+4\tau)$, so Lemma~\ref{hybrid} applies. Both $m$ and
$1/\eta$ are polynomial in $L$.

\begin{lemma}\label{boost}
Let $X$ be a set of size at most $2^B$ and let a nonempty family of
functions $D:X\to[-1,1]$ satisfy the following condition. For every
distribution $p$ on $X$ some member has $\E_p D\le-2\eta$, with
$0<\eta\le1$. For any integer $T>B/\eta^2$ there are $T$ members
whose sum is strictly negative at every point.
\end{lemma}
\begin{proof}
The empty case is immediate. Otherwise start every point at weight
one. Normalize the current weights to a distribution $p$, choose
$D$ as in the hypothesis, and multiply the weight at $x$ by
$e^{\eta D(x)}$. The factor by which total weight changes satisfies
\[
  \E_p e^{\eta D}\le 1+\eta\,\E_p D+\eta^2\le e^{-\eta^2}.
\]
After $T$ rounds the sum of weights is at most
$2^B e^{-T\eta^2}<1$. Every individual weight is then less than
one, which proves the assertion.
\end{proof}

Apply the lemma to $X=Y\times N$ with $B=2L$ and the differences
$D_f$ of Lemma~\ref{hybrid}. We may include constant tests.
For example, take $T=(2L+1)(ktm)^2$. The sum of test outputs at every positive string is strictly smaller
than at every negative string. Compare it to the smallest negative
count, accepting precisely the smaller counts. If $N$ is empty use a
constant acceptor. Counts can be compared by maintaining the bits
$[\text{count}<j]$ for all $j$ in parallel. This uses polynomially many
gates and supplies an exact promise decider.

\newpage
\section{Removing the promise}

\begin{proof}[Proof of Theorem~\ref{main}]
Keep the same verifier $H(u,x)$ and restrict its witnesses using
additional random affine equations. For a parameter string
with $s\ge1$ witnesses there is a number $j\le q+1$ for which
$\lambda=s/2^j\in[1/4,1/2]$. For example, take the least $j$ with
$2^j\ge2s$. With $X$ the number of survivors, pairwise independence
gives
\[
    \Pr[X=1]\ \ge\ \E X-\E[X(X-1)]
             \ \ge\ \lambda-\lambda^2\ \ge\ 1/8 .
\]
Choose $j$ uniformly among $0,\ldots,q+1$ and pad shorter systems
with tautologies. Every positive string now has singleton probability
at least $1/(8(q+2))$. This is the hashing step of Valiant and
Vazirani \cite{vv}.

To fix one list of systems for all positive strings, use
Lemma~\ref{boost} with the negative singleton indicators as costs.
For every distribution on positive strings the mean over systems
is at most $-1/(8(q+2))$, so some system attains that bound. Take
$\eta'=1/(16(q+2))$ and $(L+1)(16(q+2))^2$ rounds. Every positive
string is isolated by at least one system in the resulting list.

For each listed system construct the promise decider for the
restricted verifier. OR the answers. An empty input remains empty
in every test. A nonempty input has a test with exactly one witness,
which forces acceptance regardless of all answers outside the
promise. All restricted verifiers have polynomial size. The bounds
in the preceding sections depend only on size parameters and on
the fixed isolator, so the final circuit has polynomial size too.

This proves closure of polynomial-size verifier circuits under
existential quantification of polynomially many bits. Unrolling a
fixed polynomial-time deterministic verifier yields such a circuit
family. Hence every language in $\np$ belongs to $\pp$.
\end{proof}

\field{Scope}
The premise requires one explicit affine system on each invocation.
If a procedure instead supplies a circuit recognizing an affine
subset, Lemma~\ref{compress} no longer gives a polynomial-time way to
compute the score from that representation. The argument also uses
nonuniform choices of tests. It establishes no uniform randomized
SAT algorithm.

\field{Where the constant enters}
The potential argument spends at most $1+1/k$ in total over $t$
possible scales. Sharing the witness register makes $t/n$ approach
one as $k$ increases, while increasing the number of independent
regions leaves $n$ unchanged.

\newpage
\section{Formal statement and reproducibility}

\field{Proof in Lean}
In \texttt{Main.lean}, the declaration
\texttt{Iso.witness\_isolation} proves Theorem~\ref{main}.
The stronger statement for verifier families is
\texttt{Iso.circuit\_endpoint}. Both take the success guarantee as a hypothesis.
In the formal model, a nonempty solution set is affine exactly when
it is closed under $x+y+z$. Translating by any of its elements gives
a binary vector space.

\field{Circuit descriptions}
For $a$ literal slots, $n$ witness slots and gate capacity $L$,
there are $R=2+a+n+L$ references including two constants. Each
instruction chooses two references and one of 16 Boolean operations.
A binary description uses $a+R+L(16R^2+1)$ bits, with one-hot blocks
for the output and instructions. Unwritten references read zero.
Specialization fixes the program and leaves the $a$ bits available
as inputs. The isolator may inspect all syntax bits.

The formal encoding indexes bit arrays by their shape $(a,n,L)$.
To pass from the length convention in \cite[\S2]{bda}, fix the order
of the slots and a common header for the shape. A length-indexed
isolator on this encoding specializes by fixing those header bits.
Equivalently, translate the instructions to ordinary gates at one
padded length, preserving unused witness inputs. This encoding
convention costs polynomial overhead. The Lean proof checks the
concrete array format and the polynomial bound for specialization.

\field{Verification}
The verifier model has a finite control and a two-way binary tape.
The formal proof unrolls its polynomial clock and compiles the result
to bounded-fan-in gates. The included build audits dependencies of
all study theorems. The Python checks exercise finite examples.

\field{Contributions}
William Bergamo directed the investigation, designed and refined the
prompts, redirected stalled searches and requested independent checks
of the theorem and prior work. OpenAI Astra (\texttt{gpt-6.3-astra}
in Codex) developed the proof, searched the literature and prepared
the manuscript, Lean development and tests. This is a research draft.

\end{document}